\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,booktabs,array}
\usepackage[letterpaper,margin=.95in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,83,88}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A sharp position-steepness bound for equilibrium sensing and the local geometry of the Hill point},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\mathcal D}
\newcommand{\Om}{\Omega_m}
\newcommand{\Hill}{H_m}
\author{}
\newcommand{\PalomarID}{}
\begin{document}
\begin{center}
{\LARGE\bfseries A sharp position--steepness bound for equilibrium sensing and the local geometry of the Hill point\par}
\medskip
{\small Revised January 3, 2027}
\end{center}

\begin{abstract}
Mart\'inez-Corral et al.\ (PNAS, 2024) asked whether an equilibrium sensor can improve on the Hill function in either position or steepness while matching it in the other. We measure free ligand concentration in units of the first dose at which the response reaches the midpoint of its range. In these units, \(p\) is the first position of maximum absolute slope and \(s\) is its magnitude. For at most \(m\) binding sites, \(m\ge2\), we prove \(ps\le(m^2-1)/(4m)\). The right side is the Hill product, so no such improvement is possible. Only a rescaled Hill function or its complement attains equality. Near equality, the occupancy distribution at the steepest slope concentrates on the empty and fully bound states. This estimate determines the possible directions of approach to the Hill point. Steepness has a strict local maximum there, yet for \(m\ge3\) reversible sensors can approach from larger normalized positions. In a four-site example, output begins with the first bound ligand. Both characteristic doses fall, but the midpoint dose falls proportionally farther, raising \(p\) from \(0.880112\) to \(0.914901\). Lean verifies the main results, including the exact tangent cone and the four-site inequalities.
\end{abstract}

\section{Two measurements of a binding response}
At what free ligand concentration does a receptor's output change most rapidly? How steep is the response there? To compare receptors with different binding affinities, measure concentration in units of the midrange dose \(h\). For a response \(r\), let \(x_*\) be the first dose at which \(|r'|\) is greatest. Its normalized position is \(p=x_*/h\). The slope magnitude in the same units is \(s=h|r'(x_*)|\). Figure~\ref{fig:geometry} illustrates both doses. Throughout, a peak refers to the absolute slope.

Estrada et al.\ studied these two measurements in gene regulation \cite{estrada}. Mart\'inez-Corral et al.\ proposed the Hill function \(\Hill(x)=x^m/(1+x^m)\) as a universal equilibrium barrier and computed attainable regions for four and six binding sites \cite{martinez}. Write \((T,S)\) for the Hill pair. Can a response with at most \(m\) sites satisfy both \(p\ge T\) and \(s\ge S\), with at least one strict inequality?

The product \(ps=x_*|r'(x_*)|\) eliminates \(h\). The bound now depends on the response at a single dose, but which dose? Stephan's bound \(\sup_x |xr'(x)|\le m/4\) on the semi-log slope \cite{stephan} exceeds the Hill product \(TS\) by \(1/(4m)\). Here \(x_*\) maximizes \(|r'(x)|\), so at a positive peak we also know that \(r''(x_*)=0\).

That curvature condition gives the sharp product bound in Theorem~\ref{th:global} and rules out a simultaneous improvement, even when peaks tie. A gain in position alone is possible. Figure~\ref{fig:geometry} shows how a sensor that signals whenever at least one ligand is bound can achieve it. Lemma~\ref{lem:chart} explains what near equality requires of the occupancy weights. Theorem~\ref{th:cone} uses that estimate to determine how much position can change per unit of steepness lost near the Hill point.

The possible directions of approach form a wedge, the tangent cone. For four sites it opens through \(42.4^\circ\). Most of that angle lies to the left of the Hill point, where position decreases. The sensor in Section~\ref{sec:sensor} follows a path tangent to the right edge.

Appendix~A maps the numbered results and the four-site tests to their proofs in Lean.

\newpage
\begin{figure}[!ht]
\centering\includegraphics[width=.91\linewidth]{hill_geometry.pdf}
\caption{\label{fig:geometry}Four-site responses. \textbf{A.} The reversible sensor reports whether at least one ligand is bound. Relative to Hill, the midrange dose (filled circle) falls from \(10.00\) to \(9.07\) nM and the dose of greatest slope (open circle) falls from \(8.80\) to \(8.29\) nM. The normalized position \(x_*/h\) rises from \(0.880\) to \(0.915\). \textbf{B.} Two paths approach the Hill point in equal axis units. The dashed tangents bound the possible first-order directions. The right path has \(p>T\) and \(s<S\). The dotted curve is \(ps=15/16\).}
\end{figure}
\section{The sharp product inequality}
Let \(x\ge0\) denote free ligand concentration in fixed units, with all other reservoirs fixed. In a finite equilibrium ensemble, each state with \(k\) bound ligands has weight \(w x^k\), with \(w>0\), and fixed output \(o\in[0,1]\). Sum \(w\) over states of occupancy \(k\) to obtain \(\beta_k\), and sum \(wo\) over the same states to obtain \(\alpha_k\). The mean output then has the form given in \cite[Eqns.~5, 9--12]{martinez}
\begin{equation}
 r(x)=\frac{N(x)}{D(x)}=\frac{\sum_{k=0}^m\alpha_k x^k}{\sum_{k=0}^m\beta_k x^k},
 \qquad 0\le\alpha_k\le\beta_k,\quad \beta_0>0. \label{eq:model}
\end{equation}
For \(\beta_k>0\), the ratio \(\alpha_k/\beta_k\) is the mean output given \(k\) bound ligands. We call a response physical when the occupancy weights \(\beta_k\) are positive through its highest occupied degree. We also allow intermediate weights to vanish in limits.

Assume \(r\) is nonconstant. It need not be monotone. Its midrange \(M=(\inf r+\sup r)/2\) lies strictly between two values attained at finite positive doses. Continuity gives a crossing, and the nonzero polynomial \(N-MD\) has only finitely many roots. Let \(h\) be the first positive crossing. Since \(|r'|\) is continuous and tends to zero at infinity, it has a first global maximizer \(x_*\ge0\). For the response \(y\mapsto r(hy)\) we obtain
\begin{equation}
 p=x_*/h,\qquad s=h|r'(x_*)|,\qquad ps=x_*|r'(x_*)|. \label{eq:cancel}
\end{equation}

\begin{theorem}\label{th:global}
For every nonconstant response \eqref{eq:model} with integer \(m\ge2\), \(ps\le C_m=(m^2-1)/(4m)\). Equality holds precisely for rescalings of \(\Hill(x)=x^m/(1+x^m)\) and their complements. The Hill pair is a limit of physical pairs.
\end{theorem}
\begin{proof}
At an ordinary-slope peak, curvature ties the difference of conditional means to the two variances. A one-sided variance bound then leaves a sum of nonnegative terms in the product deficit.

If \(x_*=0\), the product is zero. At a positive peak \(r'\ne0\) and \(r''=0\), even in a tie. Split the weight at each occupancy into the part contributing to the output, \(A_k=\alpha_k\), and the remainder, \(B_k=\beta_k-\alpha_k\). If the slope is negative, interchange the groups. This replaces \(r\) by \(1-r\) and preserves both measurements.

Write \(A(x)=\sum_k A_kx^k,\ B(x)=\sum_k B_kx^k\) and \(q=A/(A+B)\). Both groups have positive mass at \(x>0\). Within each group the probabilities of occupancy \(k\) are \(A_kx^k/A(x)\) and \(B_kx^k/B(x)\), respectively. Denote their means by \(a,b\), their variances by \(V_A,V_B\), and the mean gap by \(d=a-b\).

Differentiating the first probability with respect to \(\log x\) multiplies it by \(k-a\), and the second by \(k-b\). Thus each mean changes at a rate equal to its variance. With \(\dd=x\,d/dx\), we have \(\dd d=V_A-V_B\). Taking the logarithmic derivative of the odds \(A/B\) gives \(\dd q=q(1-q)d\). At the peak, \(\dd^2q-\dd q=x^2q''=0\), so
\begin{equation}
 2qd^2=d^2-d+V_A-V_B,\qquad 0<d\le a\le m. \label{eq:curv}
\end{equation}
At \(x_*\), put \(u=qd,\ v=\dd q=x_*q'(x_*)=ps,\ c=(m-1)/2\). If \(d\le m/2\), then \(v\le d/4\le m/8<C_m\). Otherwise \(V_A\le a(m-a)\) by averaging \(k^2\le mk\), and \(a(m-a)\le d(m-d)\) since \((a-d)(a+d-m)\ge0\). Dropping \(V_B\ge0\) in \eqref{eq:curv} gives \(2ud\le(m-1)d\), hence \(u\le c\). Subtract \(v=u-u^2/d\) from \(C_m=c-c^2/m\) to obtain
\begin{equation}
 C_m-v=(c-u)\left(1-\frac{c+u}{m}\right)+u^2\left(\frac1d-\frac1m\right). \label{eq:deficit}
\end{equation}
Both terms are nonnegative, and the first parenthesis is at least \(1/m\). Equality forces \(u=c>0,\ d=m\), so \(a=m,\ b=0\). Since \(x_*^k>0\) for every \(k\), only \(A_m\) and \(B_0\) can be nonzero. Hence \(q=A_mx^m/(A_mx^m+B_0)\).
\end{proof}
\subsection*{The benchmark and its physical approximation}
To complete the converse and sharpness assertions, differentiate \(\Hill\). Its derivative \(mx^{m-1}/(1+x^m)^2\) has its unique maximum at \(T\), where
\begin{equation}
 T=\left(\frac{m-1}{m+1}\right)^{1/m},\quad \Hill(T)=\frac{m-1}{2m},\quad
 S=\Hill'(T)=C_m/T. \label{eq:hill}
\end{equation}
The midpoint is 1. Horizontal rescaling and output complementation preserve the measured pair. Thus the two-coordinate barrier follows from \(T,S>0\): a gain in either coordinate with the other at least its Hill value would give \(ps>C_m\). For \(m=1\) the absolute slope is proportional to \(D^{-2}\) and peaks at zero. Stephan computed the Hill product and proved the all-input semi-log bound \(\sup_x|xr'(x)|\le m/4\) \cite{stephan}. On \(\Hill\) this latter maximum occurs at 1, where its value exceeds \(C_m\) by \(1/(4m)\). Equation~\eqref{eq:curv} supplies the extra information at the ordinary-slope peak.

Positive intermediate weights preclude equality for \(m\ge2\). To approach it, take \(U=\sum_{k=1}^{m-1}x^k\), \(N=x^m+\epsilon U/2,\ D=1+x^m+\epsilon U\). A reversible occupancy path realizes these coefficients. The adjacent weight ratios are \(x\beta_{k+1}/\beta_k\) and the state outputs are \(\alpha_k/\beta_k\). The limiting responses at zero and infinity are 0 and 1. The identity \(2N-D=x^m-1\) fixes \(h=1\). Compactify with \(t=x/(1+x)\) and multiply both polynomials by \((1-t)^m\). The limiting denominator \(t^m+(1-t)^m\ge2^{1-m}\). Coefficient convergence gives uniform convergence of the transformed profiles and their first derivatives. Multiplication by \((1-t)^2\) recovers the ordinary slopes. Outside any neighborhood of the unique Hill maximizer, compactness gives a strict height gap. Hence all maximizers converge to \(T\) in ordinary units and their heights converge to \(S\).

\paragraph{A direct construction with a later peak.}
Can position exceed \(T\) if steepness falls below \(S\)? The family used in the Lean proof keeps \(h=1\), so it suffices to move the slope peak to the right. Take \(r_t=A_t/(A_t+B_t)\) with
\[
 A_t=x^m+t x+t^2\sum_{k=1}^m x^k,\qquad B_t=A_t(1),\qquad t>0.
\]
The response increases from zero to one and crosses half at one. The bound \(x|r'|\le m\) controls the tail uniformly, so convergence on a compact interval localizes every peak near \(T\). Since \(B_t>0\) is constant in \(x\), \(r_t''\) has the sign of \(Q_t=A_t''(A_t+B_t)-2(A_t')^2\). The polynomial \((Q_t-Q_0)/t\) extends continuously to \(t=0\). At \(x=T\) its limiting value is
\[
 mT^{m-2}\big[(m-1)(1+T)-4T\big].
\]
This is positive when \(m\ge3\), since \(0<T<1\). For \(0<x\le T\), \(Q_0\ge0\). Hence near \(T\) and on its left, including \(T\), \(Q_t>0\) for all sufficiently small positive \(t\). The slope is still increasing there. Since every peak lies near \(T\), each must satisfy \(p=x_*>T\).

\paragraph{Formalization and scope.}
Lean verifies that the ordered path has unique normalized detailed-balance weights at each nonnegative dose and gives the prescribed mean output. This is an equilibrium statement. The proof of Theorem~\ref{th:global} uses the second family for physical approximation. The symmetric family above gives an alternative argument.

\section{What a small product deficit implies}
How much can the underlying weights change if the measured pair barely moves? To find all directions of approach to the Hill point, we need to control those changes on the same scale as the measurements. The product deficit provides that control.
\begin{lemma}\label{lem:chart}
Fix \(m\ge2\) and put \(\delta=C_m-ps\). For \(\delta\le1/1024\), after orientation, input rescaling and common weight normalization, the response \(r=A/(A+B)\) admits coordinates
\begin{equation}
 A=x^m+\sum_{k=0}^{m-1}a_kx^k,\qquad B=1+\sum_{k=1}^m b_kx^k,\qquad
 \eta=\sum a_k+\sum b_k=O_m(\delta). \label{eq:chart}
\end{equation}
The perturbation coefficients \(a_k,b_k\) lie in \([0,1024\delta]\). The profile in the compactified input \(t=x/(1+x)\) is \(O_m(\delta)\)-close to the Hill profile in \(C^1[0,1]\).
\end{lemma}
\begin{proof}
Weight each occupancy by its contribution at the measured peak. A small deficit forces their means close to opposite ends of the occupancy interval. The integer spacing turns these estimates into bounds on every unwanted weight.

Our cutoff implies \(\delta<\min(C_m-m/8,c/(2m))\). The peak is positive and the large-gap branch applies. Equation~\eqref{eq:deficit} gives \(c-u\le m\delta,\ u>c/2,\ m-d\le md\delta/u^2\le4m^2\delta/c^2\). Integer occupancies imply
\[
 \Pr_A(k<m)+\Pr_B(k>0)\le(m-a)+b=m-d.
\]
In units \(z=x/x_*\), divide all weights by \(D(x_*)\). Both group masses \(q,1-q\) exceed \(1/8\), since \(m/8<v\le mq(1-q)\). Since \(q,1-q\le1\), the preceding sum bounds the total off-endpoint weight in these units. As \(c\ge m/4\), that weight is at most \(4m^2\delta/c^2\le64\delta\). Thus \(X=A_m\) and \(Y=B_0\) in these units are at least \(1/8-64\delta\ge1/16\). Each remaining weight is at most \(64\delta\). Set \(z=(Y/X)^{1/m}y\) and divide both groups by \(Y\). This sets \(X,Y\) to one and multiplies each degree-\(k\) weight by \(Y^{k/m-1}X^{-k/m}\le\max(1/Y,1/X)\le16\), proving \eqref{eq:chart}.

Put \(K=1024\delta\). For \(K>0\), divide the perturbation coefficients by \(K\) and form their polynomials \(U,V\) in the basis \(t^k(1-t)^{m-k}\). With \(D_0=t^m+(1-t)^m\), the compactified difference is
\[
 K\,\frac{U(1-t)^m-t^m V}{D_0(D_0+K(U+V))}.
\]
The fraction and its first derivative in \(t\) are continuous on the compact cube of normalized coefficients, \(K\) and \(t\), since \(D_0\ge2^{1-m}\). Their uniform bounds prove the estimate. At \(K=0\) the profiles coincide.
\end{proof}
\paragraph{Formalization and scope.}
The declaration \texttt{peakStability} bounds the sum of the two off-endpoint probabilities by \(16m^2\delta/(m-1)^2\) at a positively oriented local maximum under the two displayed deficit restrictions. The declarations \texttt{readout\_compact} and \texttt{compact\_chart\_dose} verify the change of coordinates, preservation of the measured pair and the compactified estimate.

\section{The tangent cone of attainable measurements}
Let \(\Om\) be the set of pairs \((p,s)\) from nonconstant physical responses with at most \(m\) sites. A tangent vector \((P,J)\) is a limit of \(((p_i,s_i)-(T,S))/t_i\) with \((p_i,s_i)\in\overline{\Om}\) and \(t_i>0\) tending to zero. Thus \(P\) and \(J\) record the first-order changes in position and steepness.
\begin{theorem}\label{th:cone}
The tangent cone at \((T,S)\) consists exactly of
\begin{equation}
 J\le0,\qquad R_-(-J)\le P\le R_+(-J). \label{eq:cone}
\end{equation}
Write \(\lambda=2/(m^2-1)\), \(\rho_j=(1-T^j)/j,\ \gamma_j=(T^{-j}-1)/j\).
With \(j=m-1\), the edge ratios are
\begin{equation}
 R_-=-\frac{T}{S}\frac{\lambda(j+1)+\gamma_j}{1-\gamma_j},\qquad
 R_+=\max\left(0,\frac{T}{S}\frac{\lambda(j-1)-\rho_j}{1-\rho_j}\right). \label{eq:edges}
\end{equation}
Every sufficiently close point of \(\overline{\Om}\) distinct from \((T,S)\) has \(s<S\). For \(m\ge3\), pairs with \(p>T\) approach it. At \(m=2\) the right tangent is vertical.
\end{theorem}

In Fig.~\ref{fig:geometry}B, a drop of one unit in steepness corresponds to a horizontal displacement of \(P/(-J)\) along a nonzero tangent. The left edge points down and left. The right edge points straight down for two sites and down and right for three or more.

\paragraph{Idea of the proof.} Vary one coefficient at a time in \eqref{eq:chart}. Each variation gives a direction in the figure. Lemma~\ref{lem:chart} lets us recover every tangent from nonnegative combinations of these directions.

\newpage
\subsection*{First variation with the measured midrange}
Write \(H=\Hill\). For fixed chart polynomials \(U=\sum_{k=0}^{m-1}u_kx^k\) and \(V=\sum_{k=1}^m v_kx^k\) with nonnegative coefficients, set \(A=x^m+\epsilon U,\ B=1+\epsilon V\). Differentiating \(A/(A+B)\) at \(\epsilon=0\) gives \(G=(U-x^mV)/(1+x^m)^2\). Taking \(U=x^k,V=0\) varies \(a_k\) alone, and \(U=0,V=x^k\) varies \(b_k\) alone. Dots denote derivatives at zero from the right, and \(G(\infty)\) denotes the limiting value. We claim
\begin{align}
 \dot h&=\frac{(G(0)+G(\infty))/2-G(1)}{H'(1)},&
 \dot x_*&=-G''(T)/H'''(T),\nonumber\\
 P&=\dot x_*-T\dot h,&J&=G'(T)+S\dot h. \label{eq:linear}
\end{align}

The midpoint requires care. When several weights change together, the minimum or maximum can move into the interior. Now let the nonnegative coefficients of \(U,V\) vary with \(\epsilon\) and converge to those of \(U_0,V_0\) as \(\epsilon\to0^+\). Use \(G\) for the variation given by \(U_0,V_0\). Put \(L=U(1)+V(1)\). For \(x\ge0\) and \(0\le k\le m\), \(x^k\le1+x^m\), so \(1+x^m\le D\le(1+x^m)(1+\epsilon L)\). Once \(\epsilon U(0)\le1\), we have
\[
 x^m+\epsilon U(x)\ge x^m+\epsilon U(0)\ge\epsilon U(0)(1+x^m).
\]
Comparison at zero gives
\[
 \epsilon U(0)/(1+\epsilon L)\le\inf r\le\epsilon U(0).
\]
Likewise, once \(\epsilon v_m\le1\), \(1+\epsilon V(x)\ge\epsilon v_m(1+x^m)\). Comparison at infinity gives the same bounds for \(1-\sup r\) with \(v_m\) replacing \(U(0)\). Thus the extreme values have the derivatives in \eqref{eq:linear} even for interior extrema. Since \(|r-H|\le\epsilon L\), all midpoint crossings tend to 1. Clearing the denominator at the midrange value \(M\) gives
\[
 \frac{h^m-1}{\epsilon}=D(h)\frac{2M-1}{\epsilon}-U(h)+V(h).
\]
Dividing by \(1+h+\cdots+h^{m-1}\) gives the asserted \(\dot h\).

Ordinary slopes converge uniformly on compact intervals. The tail bound \(x|r'|\le m/4\) \cite{stephan} then forces every peak to tend to \(T\), where the limiting slope is positive. On a neighborhood of \(T\) the quotient expands as \(H+\epsilon G+o(\epsilon)\) through two derivatives by smooth dependence on coefficients. Fermat's rule gives
\[
 0=H'''(T)(x_*-T)+\epsilon G''(T)+o(|x_*-T|+\epsilon).
\]
Since \(H'''(T)<0\), first \(x_*-T=O(\epsilon)\), then division by \(\epsilon\) yields \(\dot x_*\). The peak shift contributes zero to the first variation of height since \(H''(T)=0\). This proves \eqref{eq:linear} along every converging sequence of directions, including ties.
\subsection*{Ordering the rays and realizing the cone}\label{sec:edges}
Write \(G=\sigma x^n/(1+x^m)^2\), with \((\sigma,n)=(1,k)\) for \(a_k\) and \((-1,m+k)\) for \(b_k\). Put \(e=n-m+1,\ K=(m^2-1)/2\). Differentiating at \(T\) gives \(TG'=eG,\ T^2G''=[e(e-1)-K]G,\ T^2H'''=-KS\). Interior \(a_k,b_k\) have \(\dot h=-1/m,1/m\), respectively. Substitution into \eqref{eq:linear} gives the columns below. The endpoint perturbations give affine readouts of rescaled Hills with output span \(1/(1+\epsilon)\).

\begin{center}
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{lcc}\toprule
Direction & \(mJ/S\) & \((S/T)P/(-J)\)\\ \midrule
\(a_{m-j}\) & \(-[1+(j-1)T^{-j}]\) & \((\lambda(j-1)-\rho_j)/(1-\rho_j)\)\\
\(b_j\) & \(-[(j+1)T^j-1]\) & \(-(\lambda(j+1)+\gamma_j)/(1-\gamma_j)\)\\
\(a_0,b_m\) & \(-m\) & \(0\)\\ \bottomrule
\end{tabular}
\end{center}
For \(1\le j<m\), \((j+1)T^j>1\): for \(m\ge3\), \(T^j>T^m\ge1/2\), and for two sites \(2T>1\). Thus \(J<0\) in every column, \(1-\gamma_j>0\).

The averages \(\rho_j=(1-T)\sum_{i<j}T^i/j\) decrease and \(\gamma_j=(T^{-1}-1)\sum_{i<j}T^{-i}/j\) increase (indices start at zero). Since \(\lambda(j-1)<1\), the first ratio increases strictly: \((y-b)/(1-b)\) increases in \(y\) and decreases in \(b\) for \(y<1\). The second ratio decreases strictly. Its value at \(j=1\) is already below the first row's \(-\gamma_1\). Hence \(b_{m-1}\) gives the left edge. The horizontal change for \(a_1\) is
\[
 P_{a_1}=\frac{T}{m}\left(1+T\frac{m-5}{m-1}\right).
\]
For \(m=2\) this is negative, so \(a_0,b_m\) give the vertical right edge. For \(m=3,4\) positivity follows from \(T<1\), and for \(m\ge5\) both terms in parentheses are nonnegative. Thus \(a_1\) gives the right edge for every \(m\ge3\).

To see why these columns suffice, take a sequence defining a tangent. Approximate each closure point by a physical pair within \(t_i^2\). Then \(\delta_i/t_i\to-SP-TJ\). Lemma~\ref{lem:chart} bounds every chart coefficient divided by \(t_i\), so a subsequence converges in these scaled coordinates. Equation~\eqref{eq:linear} gives the prescribed tangent as the image of that nonnegative limit. Conversely any nonnegative vector \(v\) is realized to first order by chart coefficients \(\tau v\) with positive order-\(\tau^2\) fillers in missing intermediate degrees. The reversible path realizes each such pair.

Ratios of sums of columns are averages of their ratios weighted by \(-J\). Conversely any ratio between the endpoints is a convex combination of the two extreme ratios. Assign the corresponding fractions of \(-J\) to the two columns, dividing by their individual losses. For \(J=0\) the inequalities force \(P=0\). Finally, if distinct closure points with \(s\ge S\) approached the Hill point, normalizing by their distances and taking a subsequence would give a unit tangent with \(J\ge0\), impossible by \eqref{eq:cone}.

Explicitly, the right physical path for \(m\ge3\) has \(A=x^m+\epsilon x+\epsilon^2\sum_{k=2}^{m-1}x^k,\ B=1\). The left has \(A=x^m,\ B=1+\epsilon x^{m-1}+\epsilon^2\sum_{k=1}^{m-2}x^k\). On the right, a single bound ligand already contributes to the output, advancing the midpoint (\(\dot h=-1/m\)). On the left, states with \(m-1\) ligands still give no output, delaying the midpoint (\(\dot h=1/m\)). In each case the normalized position changes by the difference \(\dot x_*-T\dot h\) to first order.
\paragraph{Formalization and scope.}
The declarations \texttt{ray\_order} and \texttt{variationCone\_iff} verify the ordering and the exact cone of the displayed first-order columns. The declarations \texttt{tangent\_iff} and \texttt{local\_steepness} verify the measured cone and strict local conclusion.

\newpage
\section{A four-site sensor with a later normalized peak}
\setlength{\parskip}{2pt}\label{sec:sensor}
Consider the right path with \(m=4,\epsilon=1/4,\ x=[L]_{\rm free}/(10\,\mathrm{nM})\). Read out whether at least one ligand is bound. Then \(r=F/(1+F)\) with
\[
 F=x^4+(x^3+x^2)/16+x/4.
\]
For the ordered path the effective step dissociation constants are \(10\,\mathrm{nM}\,\beta_{k-1}/\beta_k\), or \(40,40,10,0.625\) nM in binding order. At 298 K the corresponding \(RT\log(K_{d,k}/(10\,\mathrm{nM}))\) values are approximately \(3.44,3.44,0,-6.87\) kJ/mol. The final dissociation constant is one sixty-fourth of the first. Common rescaling of all concentrations preserves \(p,s\).

\begin{center}\begin{tabular}{lrr}\toprule
Model calculation & Reversible sensor & Four-site Hill\\ \midrule
Midrange concentration (nM) & 9.06557 & 10.00000\\
Peak-slope concentration (nM) & 8.29410 & 8.80112\\
Normalized position \(p\) & 0.914901 & 0.880112\\
Normalized steepness \(s\) & 0.809894 & 1.065206\\
Product \(ps\) & 0.740973 & 0.937500\\ \bottomrule
\end{tabular}\end{center}
Compared with Hill, the dose of greatest slope falls by about \(6\%\), while the midrange dose falls by about \(9\%\). The ratio \(x_*/h\) therefore increases. At \(\epsilon=0.1,0.01\) the positions are \(0.895456,0.881666\), respectively. We can prove \(p>T\) at \(\epsilon=1/4\) using rational bounds alone. Multiplication of \(F''(1+F)-2(F')^2\) by 256 yields
\[
 -2x(2560x^5+240x^4+150x^3+136x^2-1521x-36).
\]
The quintic has one sign change and crosses zero, so the unique positive root gives the global slope maximum. Rational substitutions bracket \(x_*\) in \((0.8294,0.8295)\) and the solution of \(F(h)=1\) in \((0.9065,0.9066)\). Already \((0.8294/0.9066)^4>3/5\) proves \(p>T\). Monotonicity of \(F,F'\) gives \(ps>0.8294F'(0.8294)/(1+F(0.8295))^2>2/3=C_3\). Four is therefore the minimum compatible site count.

\paragraph{Inferring a minimum site count.} A calibrated product \(z>0\) requires \(m\ge\lceil 2z+\sqrt{4z^2+1}\rceil\). Positive intermediate weights give the strict integer bound \(\lfloor 2z+\sqrt{4z^2+1}\rfloor+1\). With uncertainty use a valid product lower bound. For an instrument output range of known width \(W\), divide its measured product by \(W\). If the observed excursion is smaller than \(W\), dividing by that excursion inflates the normalized slope and can overstate the minimum site count.

Two doses suffice for a separate test. For a nonconstant response and \(x>0\), \(0<r(x)<1\). Equation~\eqref{eq:model} gives \(|d\log(r/(1-r))/d\log x|=|a-b|\le m\), a log-sensitivity bound related to \cite{owen}. For \(t\ge1\), termwise comparison gives \(N(tx)\le t^mN(x)\) and \((D-N)(tx)\ge(D-N)(x)\). Thus the odds \(r/(1-r)=N/(D-N)\) can increase by at most a factor of \(t^m\).

At 10 and 20 nM the outputs are \(11/19\) and \(69/73\). Even the intervals \([0.57,0.59]\) and \([0.94,0.95]\) imply an odds ratio of at least \((94/6)/(59/41)=1927/177>2^3\), excluding three sites at a doubling. Both tests assume equilibrium, calibrated output and free dose. With one ligand sink, \([L]_{\rm tot}=[L]_{\rm free}+R_{\rm tot}\langle k\rangle\). Depletion can move the apparent slope peak \cite{hulme}.
\paragraph{Formalization and scope.}
Lean verifies the exact four-site inequalities and both site-count tests. The units and rounded values are illustrative.

\setlength{\parskip}{1pt}
\section{How the wedge narrows with site count}
\small
With equal units on the \((p,s)\) axes of Fig.~\ref{fig:geometry}B the wedge angle is \(\theta_m=\arctan R_+-\arctan R_-\). Bernoulli's inequality gives \(0\le m(1-T)\le T(T^{-m}-1)\to0\). Thus \(T=1+o(1/m)\), \(T^{m-1}=1-2/m+o(1/m)\), and \(mT/S=4+o(1/m)\). At \(j=m-1\), both \(m^2\rho_j\) and \(m^2\gamma_j\) tend to 2. Since \(\lambda(m-2)=2/m-4/m^2+o(m^{-2})\) whereas \(\lambda m=2/m+o(m^{-2})\), substitution in \eqref{eq:edges} gives \(m^2 R_+=8-24/m+o(1/m)\) and \(m^2 R_-=-8-8/m+o(1/m)\). Since \(\arctan z=z+O(z^3)\),
\[
 \theta_m=16/m^2-16/m^3+o(m^{-3})\quad\text{(radians)}.
\]
Here the tangent is taken at fixed site count before sending \(m\) to infinity.
\begin{center}
\begin{tabular}{rrrr}\toprule
Sites & Left ratio & Right ratio & Opening (degrees)\\ \midrule
2 & $-6.851661$ & 0 & 81.6963\\
4 & $-0.674145$ & 0.148421 & 42.4279\\
6 & $-0.267127$ & 0.115793 & 21.5610\\
10 & $-0.088905$ & 0.056644 & 8.3226\\ \bottomrule
\end{tabular}\end{center}
The tip seen numerically in \cite{martinez} has a positive opening angle for each \(m\ge2\). For four sites, the largest first-order position gain per unit of steepness lost is \(0.148\), about a fifth of the largest shift to the left (\(0.674\)). Lemma~\ref{lem:chart} also requires all intermediate weights to be small together in the normalized coordinates. These constraints help explain why a position gain near the tip can be hard to see in a sample. The tangent cone leaves the boundary farther from the Hill point undetermined.

\paragraph{Reproducibility.}
An independent calculation checks the rational witness, compares the differentiated profiles with the closed ray formulas, and generates Fig.~\ref{fig:geometry} from the displayed path coefficients. For a moving-extrema test, perturb the four-site Hill groups by \(\epsilon(1+2x^3)\) in \(A\) and \(\epsilon(x+3x^4)\) in \(B\). Both extrema move into the interior. Isolating positive stationary and curvature roots, then recovering the first midpoint, gives displacement quotients \((-0.137961,-4.995856)\) at \(\epsilon=10^{-6}\), approaching the predicted \((-0.137963,-4.995874)\). Complementation gives the same measurements. The plot and decimals are illustrative.

\paragraph{Formal scope.}
Assuming the equilibrium weight law, \href{https://github.com/lixiviant-ai/palomar-hill-equilibrium-sensing/tree/9725844ec4a9d3610f868a83f5f5553672941a3c}{Lean proofs} verify state grouping and all three numbered results (Appendix~A). \ifx\PalomarID\empty\else Palomar record \PalomarID.\fi

\paragraph{AI assistance.}
The author directed the investigation. Gemini Neon and GPT Astra 6.3 were the main AI tools. AI assistance included development and review of the argument, computational checks and manuscript preparation. GPT-6 in Codex assisted with the Lean proofs and preparation of the comparison package.
\begingroup\let\oldbib\thebibliography\renewcommand{\thebibliography}[1]{\oldbib{#1}\setlength{\itemsep}{2pt}}
\endgroup
\clearpage
\appendix
\setlength{\parskip}{3pt}
\section{Guide to the Lean statements}
Start with \texttt{measured\_barrier} in the Lean namespace \texttt{EquilibriumSensing}. For \(m\ge2\), it assumes the coefficient bounds in \eqref{eq:model} and two positive doses with different outputs. It constructs the first midrange crossing \(h\) and the first slope peak \(x_*\), then proves the joint Hill barrier.

\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}l@{}}
\toprule
Paper result & Lean declarations & Status\\ \midrule
Grouping, scaling, one site & \texttt{group\_states}, \texttt{normalized\_readout}, \texttt{one\_site} & Checked\\
First crossing and peak & \texttt{first\_midpoint}, \texttt{first\_peak} & Checked\\
Sharp product and equality & \texttt{measured\_barrier}, \texttt{barrier}, \texttt{strict\_barrier} & Checked\\
Hill root and uniqueness & \texttt{hill\_exists}, \texttt{hill\_peak} & Checked\\
Physical sharpness and later peaks & \texttt{physical\_approximation}, \texttt{reversible\_path} & Checked\\
Occupancy concentration & \texttt{peakStability} & Checked\\
Chart and profile estimate & \texttt{readout\_compact}, \texttt{compact\_chart\_dose} & Checked\\
Linear variation cone & \texttt{ray\_order}, \texttt{variationCone\_iff} & Checked\\
Measured cone and local steepness & \texttt{tangent\_iff}, \texttt{local\_steepness} & Checked\\
Four-site example & \texttt{certificate} & Checked bounds\\
Site count and dose test & \texttt{site\_ceiling}, \texttt{site\_floor}, \texttt{dose\_bound}, \texttt{doubling\_excludes\_three} & Checked\\
Opening angle & \texttt{opening\_angle\_limit}, \texttt{opening\_angle\_second\_order} & Checked\\
Tables, figure and energy estimates & Rounded model calculations & Numerical\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Conventions.}
In \eqref{eq:model}, Lean uses \(a_k=\alpha_k\) and \(b_k=\beta_k-\alpha_k\) before chart normalization. The coefficient functions have domain \(\mathbb N\). Sums stop at \(m\), so a shorter list can be padded by zeros. Taking the range over strictly positive inputs gives the same bounds as adjoining the limiting endpoint values. The term \texttt{Peak} allows ties. Positivity of denominators in the physical domain follows from the constant term. The formula at negative doses carries no physical meaning.

\paragraph{Model boundary.}
The comparison starts from finite equilibrium weights and groups them as in Eq.~\eqref{eq:model}. It includes the ordered-path realization with unit backward rates, but does not derive the coefficient law for arbitrary biochemical networks. All measurements refer to free ligand and the stated output scale.

\begin{thebibliography}{9}\small
\bibitem{estrada} J. Estrada, F. Wong, A. DePace and J. Gunawardena.
\href{https://doi.org/10.1016/j.cell.2016.06.012}{Information integration and energy expenditure in gene regulation}. \emph{Cell} 166 (2016), 234--244.
\bibitem{martinez} R. Mart\'inez-Corral, K.-M. Nam, A. DePace and J. Gunawardena.
\href{https://doi.org/10.1073/pnas.2318329121}{The Hill function is the universal Hopfield barrier for sharpness of input--output responses}. \emph{Proc. Natl. Acad. Sci. USA} 121 (2024), e2318329121.
\bibitem{stephan} M. Stephan. \href{https://arxiv.org/abs/2606.11426v1}{Sharpness characterizes Hill functions}. arXiv:2606.11426v1 (2026).
\bibitem{owen} J. A. Owen and J. M. Horowitz. \href{https://doi.org/10.1038/s41467-023-36705-8}{Size limits the sensitivity of kinetic schemes}. \emph{Nature Communications} 14 (2023).
\bibitem{hulme} E. C. Hulme and M. A. Trevethick. \href{https://doi.org/10.1111/j.1476-5381.2009.00604.x}{Ligand binding assays at equilibrium: validation and interpretation}. \emph{British Journal of Pharmacology} 161 (2010), 1219--1237.
\end{thebibliography}
\end{document}